\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\kiwititle{Split Kronecker squares}{Both halves of a universal tensor square for the symmetric groups}
\kiwiauthor
\date{January 3, 2027}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ind}{\operatorname{Ind}}

\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\newcommand{\one}{\mathbf{1}}
\newcommand{\repo}{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop}
\begin{document}
\begin{abstract}
For every $n\ge10$ we exhibit a self-conjugate partition of $n$ whose
complex Specht module has all the irreducible constituents allowed in
each half of its tensor square, simultaneously. This proves the refined
Heide--Saxl--Tiep--Zalesski conjecture of Bessenrodt and Bowman. We also
determine both supports for every staircase. Nie gives proofs of both
results, and Nwabuisi also proves the staircase result. The key device for passing
from triangular to arbitrary degrees is an orthogonality test for a
conjugate of tensor exchange. It gives control of transposed targets
even though transposing a target need not preserve its exchange sign.
The Lean proof reduces degrees $10$ through $64$ and staircase
indices $4$ through $7$ to explicit character calculations performed
outside Lean.
\end{abstract}
\maketitle

\section{One partition for both squares}
Write $S^D$ for the complex Specht module of shape $D\vdash n$.
The flip $F(x\otimes y)=y\otimes x$ splits its tensor square into
$\Sym^2 S^D$ and $\bigwedge^2 S^D$. We say that a target $\lambda$
has \emph{both signs} if $S^\lambda$ occurs in both spaces. Call a tensor square
\emph{universal} if every irreducible occurs in it. Even a universal
square may miss attainable constituents in each half.
Bessenrodt and Bowman~\cite[p.~897]{BB} give the example $D=(4,4,2,2)$.
Here $(9,3)$, $(8,4)$ and $(7,5)$ occur only symmetrically, while
$(10,1,1)$ and $(9,1,1,1)$ occur only in the exterior square.

Three targets can never have the exterior sign. Restriction to
$S_{n-j}\times S_j$ is multiplicity-free for $j=0,1,2$ by Pieri, and
its irreducibles have invariant symmetric forms. Thus the exterior
square has no invariant under this subgroup, whereas $(n-j,j)$ has
one whenever it is a partition. Moreover, the sign character occurs
in the ordinary square exactly once if $D=D'$ and otherwise never,
by Schur's lemma and $S^D\otimes\sgn\simeq S^{D'}$. Here a prime
denotes transposition. For a self-conjugate source the flip on that
line is $(-1)^{(n-d(D))/2}$, where $d(D)$ is the number of diagonal
cells \cite[Theorem 6.1]{BB}.

\begin{theorem}[Bessenrodt--Bowman, Conjecture 10.3]\label{all}
For every $n\ge10$ there is a self-conjugate $D\vdash n$ for which
every target outside
\[
  (n),\quad (n-1,1),\quad (n-2,2),\quad (1^n)
\]
has both signs. The first three occur only in the symmetric square
and the last occurs once with the sign given above. Furthermore,
for \emph{any} self-conjugate $D$ whose exterior square contains
every target outside this list, the ordinary square contains every
irreducible.
\end{theorem}

The last assertion follows at once. Twisting one factor by $\sgn$
fixes the ordinary square up to isomorphism. The transposes of the two
nontrivial two-row exceptions occur by hypothesis, so the exceptions
themselves occur. Self-duality and the sign twist give the other two.
In particular, to prove the first assertion it suffices to obtain both
signs off the list.

Put $\rho_m=(m,m-1,\ldots,1)$ and $N_m=m(m+1)/2$.
\begin{theorem}[Bessenrodt--Bowman, Conjecture 10.2]\label{stair}
For $D=\rho_m$, $m\ge1$, the same support description holds in degree
$N_m$, omitting invalid partitions. The sign character is exterior precisely
when $m\equiv2\pmod4$. There is one extra exception at $m=3$, where
$(2,2,2)$ occurs only in the symmetric square.
\end{theorem}

\subsection*{Related work and chronology}
Heide, Saxl, Tiep and Zalesski~\cite[Remark 1.3(3)]{HSTZ} raised
the question of universal tensor squares for alternating groups.
Pak, Panova and Vallejo~\cite[Conjectures 1.1 and 1.2]{PPV} give
the symmetric-group analogue and Saxl's staircase conjecture.
The ordinary square results of OpenAI~\cite{Saxl,Universal}, including
the cyclic construction presented by Slonim~\cite{Sl}, supply both the
sources and much of our machinery. For ordinary squares Panova~\cite{Pan}
also proves universality for all sufficiently large self-conjugate
nonsquare partitions with first row at most $C\sqrt n$, for fixed $C$.

Nwabuisi~\cite[Theorem 5.9]{Density} obtained both signs simultaneously
on a density-one family in sufficiently large degree, with a quantitative
estimate on the two multiplicities. Version~2, dated 17 December 2026 on Hexagon~\cite[Theorem 5.11 and
(73)]{DensityTwo}, also gives an orthogonality bound for staircases
and leaves open which targets it reaches.
Nie~\cite[Theorem~1.1]{NieHook} obtains both signs with nearly equal
multiplicities when $H(D)^2 H(\lambda)\le 2^{-128} n^2$, where
$H$ denotes the largest hook length. Our question concerns
support even at the edges of the set of partitions.

Both my staircase proof~\cite{First} and my proof for all
$n\ge10$~\cite{AllFirst} were pushed to GitHub on 17 December 2026.
Nie~\cite[Theorem 1.1]{NieStair}, in a preprint dated 27 December,
proves Theorem~\ref{stair}. Nwabuisi's preprint of 28 December
\cite[Theorem 1]{Refined} also proves it. All three proofs use row
cuts of the cyclic module and compare the numbers of rows
of constituents on two disjoint sets of labels to force orthogonality
under exchange. Nie starts from Nwabuisi's bound~\cite[(73)]{DensityTwo}
and uses an integral flow to construct the required tableau.
In \cite[Lemmas 4--6]{Refined} the small block can have
any type of the prescribed height, and a binary matrix with specified
entries gives a sufficient criterion. Here we fix a hook and constrain
the number of colors from the large block in each column. For the
remaining critical hook we count isolated corners by branching, where
\cite[\S6]{Refined} uses estimates on cycle counts.

Nie's preprint of 28 December~\cite[Theorem 1.1]{NieAll} also proves
Theorem~\ref{all}. It uses the same enlarged staircase from
\cite[\S3]{Universal} and a similar orthogonality argument after a
sign twist. The Littlewood--Richardson tests and the treatment of
bands differ. In degrees 10 through 64 Nie uses character sums,
with the same witnesses as Table~\ref{witness} except in degree 64.
Nie also estimates how many partitions achieve both supports for each
placement of the sign character. A further paper~\cite{NieProb}
shows that almost every self-conjugate partition achieves both
and determines the rate at which the failure probability tends to zero.
These dates concern the manuscripts alone.

\subsection*{Plan}
Our first objective is a result \emph{inside} a cyclic submodule, since
a copy in the full square may disappear in a subsequent projection.
Sections~\ref{cyc}--\ref{hook} establish this result and finish the
staircase case. Section~\ref{packets} describes two ways of using the
extra boxes in a general degree. One keeps the cyclic submodule on
a smaller staircase. The other twists one layer by sign before taking
the flip projections. We apply these constructions in
Sections~\ref{narrow}--\ref{finite}. Section~\ref{character} gives
the finite witnesses and character calculation.

\section{The cyclic submodule and its two projections}\label{cyc}

For a shape $\theta$ let $W(\theta)$ be the span under diagonal relabeling
of $e_p\otimes e_q$ where $e_p$ is the usual column-antisymmetrized
polytabloid and $q$ is obtained by reversing each row of $p$. This span
is flip-stable since the relabeling that exchanges $p$ and $q$ is an
involution. Set $W_m=W(\rho_m)$ and $N=N_m$.

We recall the following inputs \cite{Saxl,Sl}. In Slonim's numbering,
Lemma 1.2 gives every ordinary type in $W_m$. Lemmas 4.2 and 4.3 give
a quotient
\begin{equation}\label{cut}
 W_m\twoheadrightarrow
 \Ind\bigl(W((m,\ldots,m+1-s))\boxtimes W_{m-s}\bigr)
 \qquad(1\le s<m)
\end{equation}
from the Young subgroup on the two sets of entries. For $s=1$ the
first factor is trivial. For $s=2$ it is the full square of
$S^{(m,m-1)}$. This contains every type of at most four rows once
by Brown, van Willigenburg and Zabrocki~\cite[Corollary 4.1]{BWZ}.
The exterior types are precisely those with three odd parts
\cite[Theorem 7.11]{BB}.

The quotient intertwines flip with the product of the flips. Indeed,
keep pairs of tabloids whose entries above the cut form the same set,
then separate the two parts of each tabloid. In the generator expansion
the common upper set can only be the original one. Otherwise, in each
tableau the sum of column indices of entering labels equals that of
departing labels, as the permutations act within columns. But the sum
of the two indices for a label is its original row length plus one,
strictly smaller below the cut. For the original set the permutations
factor, and the translates have disjoint supports for distinct allocations
of the two sets. The argument works for every strictly decreasing shape.
Thus an occurrence with both signs in one factor propagates through
any positive Littlewood--Richardson coefficient with an ordinary
occurrence in the other.

We will often use the constituent of a skew shape obtained by sorting
its column lengths in decreasing order and taking these as columns.
Indeed, writing $1,2,\ldots$ down each skew column gives a
Littlewood--Richardson tableau. The skew tops give weak increase along
rows, and each reading prefix contains the predecessor of every entry
larger than one in the same column.

\subsection{Orthogonality on two blocks}
The comparison of row counts on disjoint blocks below also underlies
Nwabuisi's staircase bound~\cite[(73)]{DensityTwo}. We use it with a
fixed hook on the smaller block.

Regard the tabloids of shape $\rho_m$ as ordered blocks of labels
of sizes $m,m-1,\ldots,1$. For a tabloid $u$ take a unit polytabloid
$x_u$ whose \emph{columns} are those blocks. It is determined up to
sign. Use orthogonal real models and extend scalars. Self-conjugacy
gives an orthogonal intertwiner $Jg=\sgn(g)gJ$ on $S^{\rho_m}$.
Slonim's injection \cite[Lemma 4.1 and \S5]{Sl} takes the form
\[
 M^{\rho_m}\otimes\sgn\hookrightarrow W_m,\qquad
 I(u\otimes 1)=x_u\otimes Jx_u.
\]
Indeed the second factor at the generator in that construction is
a nonzero vector fixed by the column subgroup. This line has dimension
one by Young's rule and contains $Jx_u$. The two choices of sign cancel.

A nonzero matrix entry of $I^*FI$ between $u,v$ requires that each
block of $u$ meet each block of $v$ at most once. A common transposition
would fix $Jx_u$ and negate $x_v$. The incidence matrix must therefore be
$\one_{i+j\le m+1}$, by removing the full first row and exhausted last
column in succession.

Take $2\le j\le m/2$. Group the first $j$ blocks, the middle blocks
and the last $j$ blocks. On each allocation of label sets keep
the top types of height less than $j$, the whole middle module, and
the bottom type $\mu=(C+1,1^{j-1})$, $C=\binom j2$. This last type
dominates $\rho_j$. Sum over allocations to get a submodule $X$
before the sign twist. A nonzero pairing requires the bottom label
set $B$ of the first allocation to lie within the top set of the
second, by the incidence matrix. The block of the pairing then
intertwines $S_B$, which preserves both allocations. On one side
the selected type has $j$ rows and on the other every restricted
type has fewer by branching. The common sign twists cancel in this
comparison. Consequently $I(X\otimes\sgn)$ is orthogonal to its flip,
so both $(1\pm F)/2$ are injective there.

By Young's rule, $\lambda$ thus has both signs in $W_m$ if $s_{\lambda'}$
occurs in
\begin{equation}\label{hookprod}
  s_\mu s_\eta h_{m-j}h_{m-j-1}\cdots h_{j+1}
\end{equation}
for some $\eta$ of height less than $j$ dominating
$(m,\ldots,m+1-j)$. Here $s$ and $h$ denote Schur and complete
symmetric functions.

\begin{lemma}\label{colors}
Suppose $\mu'=(j,1^C)\subseteq\lambda$. Set $z_i=\lambda_i-\mu'_i$,
$G(t)=\sum_i\min(t,z_i)$ and $T_t=tm-\binom t2$. It suffices that
\[
 G(t)\ge
 \begin{cases}
 T_t&1\le t<j-1,\\
 T_{t+1}&j-1\le t\le m-j-1.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Distribute the colors of multiplicities $m,\ldots,j+1$ among columns
of heights $z_i$, at most once per column for each color and with
at most $j-1$ of the first $j$ colors in any column. Use unit edges
from colors to columns, passing the first $j$ colors through a gate
of capacity $j-1$ at each column. For $a$ top and $b$ middle colors
on the source side of a cut the available capacity is
$G(\min(a,j-1)+b)$ by minimizing separately at each column.
This covers their demand by the displayed inequalities, using $T_{a+b}$
as an upper bound. Integral max-flow fills the columns.

Let $\delta$ be the sorted-column constituent of $\lambda'/\mu$
and form $\eta$ by sorting the top loads $x_i$ as columns.
Its first $t$ rows have size $\sum_i\min(t,x_i)$, enough for the
first $t$ top colors. Also $\eta\subseteq\delta$. Matching the $x_i$
in decreasing order with the decreasing $z_i$ can only increase
$\sum_i\min(t,z_i-x_i)$, since removing an inversion balances two
differences with fixed sum. Thus the sorted-column constituent of
$\delta/\eta$ dominates the middle content. Two applications of the
skew rule and Young's rule give \eqref{hookprod}.
\end{proof}

\section{Induction on staircases}\label{induction}
Write $w=\lambda_1$, $H=\ell(\lambda)$ and $W_i=\sum_{a\le i}\lambda_a$,
padding by zeros. We first cover targets too narrow for the row cuts.

\begin{lemma}\label{narrowstair}
Let $m\ge10$, $2\le w<m$ and $W_4\le2m-1$. Then $\lambda$ has
both signs in $W_m$.
\end{lemma}
\begin{proof}
Let $j_0$ be least with $\binom{j_0}2\ge m$, except that $j_0=5$
for $m=11,12$. Put
\[
 j=\min\{j_0,w,m-\lambda_2,\max\{k:1+\tbinom k2\le H\}\},
 \qquad C=\tbinom j2.
\]
Then $2\le j\le m/2$ since $\lambda_2\le m-2$ and
$\binom{j_0-1}2+1\ge2j_0$ for $j_0\ge7$, with smaller cases
immediate. We have $\mu'\subseteq\lambda$ and $z_i\le m-j-1$.
For the first two rows use $w<m$ and $\lambda_2\le m-j$.
For row three use the same second bound if $j\ge3$ and
$\lambda_3\le(2m-1)/3$ otherwise. Later rows have length at most
$p=\lfloor(2m-1)/4\rfloor$.

First let $j-1\le t\le m-j-1$. If $\lambda_4\le t$, at most three
terms exceed $t$. With $a=m-j-1-t$,
\[
 N-N_j-G(t)\le3a\le a(2j+a+1)/2=N-N_j-T_{t+1}.
\]
Otherwise put $R(k)=\sum_i\min(k,\lambda_i)$. At $k=t+1$,
$R(k)\ge k(4+(N-2m+1)/p)\ge(m+2)k$ by clipping the tail.
With $D=\#\{i>C+1:\lambda_i>t\}$ this gives
\[
 G(t)\ge R(t+1)-j-C-D\ge T_{t+1}+j-D.
\]
Indeed the loss is at most $j$ in row one, one in each of the next
$C$ rows and one per counted tail row. If $D>j$ and $C\ge m$,
rows $2$ through $C+2$ already contribute $(C+1)t\ge T_{t+1}$
since $\binom{t+1}2\ge m$.

Suppose $D>j$ and $C<m$. The height constraint is slack, and
$j=m-\lambda_2$ would give $W_4\ge2(m-j)+2j$. Also $j=j_0$
would require $m=11,12$ and $j=5$, whence $D\le\lfloor N/5\rfloor-11
\le4$. Thus $j=w$, $t=j-1$, $\lambda_4=j$ and $m\ge2j+1$.
Only untrimmed rows of length $j$ contribute to the excess, at most
$\lfloor N/j\rfloor-C-1\le N_{m-j}-N_j$. For the last bound,
$\lfloor N/j\rfloor+j-1\le N_{m-j}$ holds at $m=2j+1$ for $j\ge4$
and at $m=10$ for $j=2,3$, then persists on incrementing $m$.
This gives $G(j-1)\ge T_j$.

For smaller $t$, concavity reduces the task to $G(j-1)\ge m(j-1)$.
This follows from $T_j$ if $C\le m$. Otherwise $j=j_0$ and $C<m+j$.
If $\lambda_4\ge j$, the preceding estimates give $T_j+j$ when
$D=0$, or at least $(C+1)(j-1)$ otherwise. If $\lambda_4<j$ use
$G(j-1)\ge N-N_j-3(m-2j)$. Twice its lower bound minus twice the
required amount is $m^2-(2j+3)m-j^2+11j$, nonnegative for $j=6$
and $m\ge13$, $j=7$ and $m\ge16$, and for $j\ge8$ by
$m\ge\binom{j-1}2+1\ge3j-2$. Apply Lemma~\ref{colors}.
\end{proof}

\begin{proposition}\label{cyclicprop}
For $m\ge8$, every $\lambda\vdash N_m$ of height at least three has
both signs in $W_m$, with possible exceptions
$(1^N)$ and $(m,1^{N-m})$.
\end{proposition}
\begin{proof}
The program \nolinkurl{kronecker-refined-all-verifier.js} checks
these base cases and the integer test for $8\le m\le27$ in
Section~\ref{hook}. Build a table of guaranteed signs
in order $m=1,\ldots,9$, iterating over partitions by decreasing
first part and recursively bounding subsequent parts by their predecessor.
On at most two rows mark $+$ by successive single-row cuts and
dominance of $\rho_m$ by the target. On the sign partition mark its known
sign by ordinary cyclic occurrence. Otherwise take the union of the
following contributions.
\begin{enumerate}
\item Keep the signs after every horizontal $m$-strip removal.
\item For $m\ge3$ and every contained $\nu$ of size $2m-1$ and at
most four rows, take the signs on the sorted-column constituent of
$\lambda/\nu$ at level $m-2$, reversing them if $\nu$ has three odd parts.
\item Add both signs if Lemma~\ref{colors} applies for any $j$.
\end{enumerate}
The counts at height at least three still lacking a sign are respectively
$0,1,4,7,6,3,5,2,2$. At levels eight and nine the two are precisely
the stated exceptions. The table uses only \eqref{cut} and the preceding
tests.

Now take $m\ge10$. Lemma~\ref{narrowstair} applies if $w<m$
and $W_4<2m$, apart from sign. For $w\ge m$ remove a horizontal
$m$-strip. The possible residual widths fill
\[
 [\max(w-m,\lambda_2),\,\min(w,w-m+\lambda_2)]
\]
by varying the number of selected columns of height one, choosing
rightmost columns within ties. If $H=3$, size gives $w>m$ and the
rightmost $m$ columns leave height three, excluding both bad shapes.
If $H>3$ the height stays at least three. When $w>m$, either
$\lambda_2\ge m$ and one can retain width $w$, or the interval contains
at least two consecutive integers, so we can avoid $1,m-1$.
For $w=m$ the remainder is the tail of $\lambda$. Its two possible
exceptions give the excluded critical hook or $(m,m-1,1,\ldots,1)$.
We defer the latter. Otherwise apply induction in \eqref{cut}.

It remains to consider $w<m$ with $W_4\ge2m$ and the deferred shape.
Both have $H\ge7$ by size. Set $E=N-H$. Take a subshape $\nu$ of
size $2m-1$ with $t=4$ rows, except use $t=3$ if $W_3\ge2m-1$
and $E=3m-8$. Trim the first $t$ rows keeping their first column.
The sorted-column constituent $\eta$ of $\lambda/\nu$ has height at
least $H-4\ge3$. If it is exceptional at $m-2$ then
$H\ge N_{m-2}-(m-3)$, so $E\le3m-4$. The first residual column
is longest since $\lambda'_2\le4+E-(W_4-4)\le m+4<H-4$.
Hence the area outside that column is $E'=E-(2m-1-t)$.
For $t=3$ it is $m-4$, neither zero nor $m-3$. For $t=4$ it is
positive, and equality to $m-3$ requires $E=3m-8$, $W_3<2m-1$.
In this last case take the first two rows entirely in $\nu$, possible
since $W_2\le2m-3$ and $W_4\ge2m$. The remainder has width at most
$\lambda_3\le(2m-2)/3<m-2$, ruling out the critical hook. The two-row
cut now completes the induction.
\end{proof}

\section{The critical hook and the boundary rows}\label{hook}

The hook left over by Proposition~\ref{cyclicprop} is needed only
in the full tensor square. There we can compare its multiplicity
with the trace of exchange.

\begin{lemma}
For $m\ge8$, the type $(m,1^{N-m})$ has both signs in
$(S^{\rho_m})^{\otimes2}$.
\end{lemma}
\begin{proof}
Write $g_r$ for the ordinary multiplicity of $(N-r,1^r)$, equal
to that of its transpose. Put $g_{-1}=0$. For a skew module
$X_\alpha=S^{\rho_m/\alpha}$ write $P(X)=\langle X,X\otimes\sgn\rangle$,
using the character inner product. Inducing
$\one_{N-r}\boxtimes\sgn_r$ and applying Pieri gives
\[
 A_r=g_r+g_{r-1}=\sum_{\substack{\alpha\subseteq\rho_m\\|\alpha|=N-r}}
 P(X_\alpha).
\]
Indeed restriction of the two factors first pairs equal left labels
and then pairs the right modules against the sign twist.

We claim $A_r\ge(m-r+1)A_{r-1}$ for $1\le r<m$.
With $r-1$ cells removed there are at least $m-r+1$ original corners
left. Removing any one adds an isolated cell to the skew shape.
This induces its module $X$ up by one letter, say to $UX$.
Write $D$ for restriction. Both operations commute with sign twists
and $DU=1+UD$ by branching. If the old skew shape has $u$ isolated
cells then $X=U^uY$ by skew factorization. Hence
$DX\ge uU^{u-1}Y$ in character order for $u>0$, and
\[
 P(UX)=P(X)+P(DX)\ge(1+u)P(X)
\]
by pairing this bound with $DX\otimes\sgn$ and using adjunction.
The new shape has exactly $u+1$ parents. Its isolated cells are
precisely the original corners that can be restored, since all their
upper and left neighbors belong to the retained shape. Dividing by
this count before summing proves the claim. In particular $A_0=1$
and $g_{m-1}\ge A_{m-1}-A_{m-2}\ge m!/2$.

Let $b_r$ be the flip trace on the multiplicity space of the
\emph{transpose} hook, $b_{-1}=0$. Use instead the restriction
against $\sgn_{N-r}\boxtimes\one_r$. The left labels must be
conjugates, the right labels equal. Unequal left labels interchange,
contributing zero trace. For equal left labels $\alpha=\alpha'$
and right label $\beta$, the two pairing lines have absolute trace
one and flip on the multiplicity factors has trace
$c^{\rho_m}_{\alpha,\beta}$. Thus
\[
 |b_r+b_{r-1}|\le
 \sum_{\substack{\alpha=\alpha'\subseteq\rho_m\\|\alpha|=N-r}}
 \sum_{\beta\vdash r} c^{\rho_m}_{\alpha,\beta}.
\]
Each coefficient is at most $f^\beta=\dim S^\beta$, by the lattice
reading word. Write $d=\lceil m/2\rceil$. A self-conjugate $\alpha$
with $d-c$ diagonal cells is encoded by the decreases from the
staircase arms $m+1-2i$, recording missing arms as $-1$ in $\alpha$.
The decreases sum to $(r+c)/2$. For all $r<m$ together this gives
at most $\binom{d+\lfloor(m-1+d)/2\rfloor}{d}\le2^{5m/4+1/4}$
choices. Cauchy--Schwarz and $\sum_\beta(f^\beta)^2=r!$ give
$\sum_{\beta\vdash r}f^\beta\le2^{(m-1)/2}\sqrt{(m-1)!}$. Hence
\[
 |b_{m-1}|\le\sum_{r<m}|b_r+b_{r-1}|
 \le 2^{7m/4}\sqrt{(m-1)!}<m!/2\qquad(m\ge28),
\]
checking the last comparison at 28 and taking consecutive ratios.

For $8\le m\le27$ the following integer test sharpens the bound.
Use the involution numbers $I_0=I_1=1$,
$I_r=I_{r-1}+(r-1)I_{r-2}=\sum_{\beta\vdash r} f^\beta$
by Robinson--Schensted. The missing diagonal hooks have total size
$c(2c+(-1)^m)$. Distributing the remaining arm decreases gives
\[
 2|b_{m-1}|\le 2\sum_{r=0}^{m-1} I_r
  \sum_{\substack{0\le c<d\\u=(r-c(2c+(-1)^m))/2\in\mathbb Z_{\ge0}}}
  \binom{d-c-1+u}{u}<m!
\]
by substitution for these twenty integers. Thus the trace has smaller
absolute value than the dimension, as required.
\end{proof}

\subsection{Addition of sources}
Realize multiplicity vectors by simultaneous highest weights
$(D,D,\lambda)$ in $\Sym(A\otimes A\otimes B)$ for sufficiently
large alphabets, by Schur--Weyl duality. Multiplication adds the
weights componentwise and multiplies flip signs. The product is nonzero
since the polynomial algebra is a domain. Also transposing a source
preserves the signs, by twisting both factors by $\sgn$. We can
therefore take the multiset union of source rows and still add the
outputs componentwise.

For $\rho_4$ the two multiplicities at $(7,3)$ are $(11,4)$ and at
$(5,5)$ are $(4,2)$ by \eqref{class}. For $(N-j,j)$, $3\le j\le N/2$,
subtract $(7,3)$ when $j=3,4$ and $(5,5)$ otherwise. For $m\ge8$
the result is a partition dominating $(m,\ldots,5)$, since the first
row is at least $N/2-5\ge m$. Successive single-row cuts on that
strictly decreasing source and Young's rule give ordinary occurrence.
Adding $\rho_4$ vertically gives both signs.

\begin{proof}[Proof of Theorem~\ref{stair}]
For $m\ge8$ combine this argument with Proposition~\ref{cyclicprop}
and the hook lemma. Ordinary cyclic support gives the exceptional
occurrences, and the introductory argument fixes their signs.
For $m\le7$ use the character calculation of Section~\ref{character}
on all targets left unsettled by the table in
Proposition~\ref{cyclicprop}. The extra symmetric-only entry at $m=3$
is $(2,2,2)$. Substitution of $d=\lceil m/2\rceil$ gives the asserted
sign rule.
\end{proof}

\section{Enlargement and projection}\label{packets}

Let $n\ge65$ and take $m$ largest with $N_m\le n$ and
$N_m\equiv n\pmod2$. Then $m\ge10$. Write
\[
 N=N_m,\quad n=N+2r,\quad b=\lfloor r/2\rfloor,\quad
 \delta=r\bmod2,\quad K=2m-1,\quad T=K+r.
\]
Comparison with the next triangular number of the same parity gives
$r\le(m-1)/2$ for odd $m$ and $r\le3m/2+2$ for even $m$.
Use the self-conjugate source $L$ of \cite[\S3]{Universal}
whose columns, in order, have lengths
\begin{equation}\label{source}
 m+b+\delta,\quad m+b-1,\quad m-2,\ldots,3,\quad
 2^{b+1},\quad 1^{1+\delta}.
\end{equation}
Counting rows gives the same list. Its diagonal size is
$\lceil m/2\rceil$. We assume $r>0$ since $r=0$ is
Theorem~\ref{stair}. The first two columns have area $T$.

\subsection{Keeping a smaller staircase}
Use the column-alternating word model, with the letters $1,\ldots,h$
alternated on each column of height $h$. In a pair of words call
$a+b-1$ the output of the pair of letters $(a,b)$. Group source columns
into packets with the same positions in both layers. On a packet retain
words whose outputs belong to its prescribed interval. We use the
following facts from \cite[\S5]{Universal}.
\begin{itemize}
\item Disjoint ordered intervals give the full induction of the local
projected images in a quotient. Permuting the packet allocations
produces disjoint sectors. The quotient respects the product flip
because every output is unchanged by exchange.
\item Lengths $u,u-1$ in $[u-1,u]$ give all types with at most
four rows. Lengths $v+2,v$ in $[v,2v+3]$ give all such types having
some odd column height. These alternatives apply to the first pair
in \eqref{source} for $\delta=0,1$, respectively.
\item A column of length $u$ at output $u$ gives the trivial type by
opposite ordering of the letters. Equal lengths taken together still
give the trivial type by averaging. Indeed on a column all surviving
terms have the same coefficient up to a common sign.
\end{itemize}

For $2\le k\le m-2$ take as bottom packet all lengths at most $k$,
projecting to outputs $\le k$. Its shape is
$C_k=\rho_k+(b+\delta,b)$, with rowwise addition.
In the staircase part the coordinate word assigning $(i,j)$ to
cell $(i,j)$ survives. By the coordinate-line description
\cite[Lemma 5.2]{Universal}, in the dual the two equal-letter block
systems give the pair of alternating vectors on rows and columns
after two identical sign twists. These twists cancel and their
intertwiners preserve flip. The orbit is $W_k$, since on reflecting
rows the pairs of old and new column indices run exactly once through
all $(a,b)$ with $a+b\le k+1$. Duality preserves types and signs.

The addition rule of Section~\ref{hook} survives letter projection.
In the invariant tensor description of a highest-weight vector,
projection to allowed pair letters $E$ acts by the algebra map
\[
 \Sym(A\otimes A\otimes B)\longrightarrow \Sym(E\otimes B).
\]
Taking invariants under diagonal permutations is exact, so a surviving
multiplicity is represented by a highest-weight vector with nonzero
image. Two such images multiply to a nonzero polynomial. We add
weights before projecting, which avoids any stability requirement on
$E$ under the two Borel groups.

Consequently $C_k$ supplies $\mu+\eta$ if $\mu$ occurs in $W_k$
and $\eta$ is a surviving short type of size $r$. Both signs on $\mu$
suffice for both signs on the sum. For $k\ge3$ all short letters
are retained. By \cite[Theorems 7.8, 7.11]{BB} we may use any
$\eta$ of height at most four for odd $r$, and for even $r$ any
such type with all rows even or with four odd rows. For $k=2$
we need only $(r)$, obtained by opposite ordering on the columns
of length two and output one on the possible singleton.

To allocate several packet types to a target, divide each target
column into integer loads and sort each packet's loads as its columns.
The induction contains the target by Pieri on single columns and
horizontal addition of Littlewood--Richardson coefficients
\cite[Lemma 2.3]{Universal}. In particular a pair supplying all types
of height at most four can take up to four cells per column.
Within $C_k$ there is an extra constraint. Since the columns of
$\mu+\eta$ are the multiset union of their columns, the two types
must use \emph{disjoint} target columns in this construction.

\subsection{Turning the target around}
An ordinary occurrence on the transpose does not specify a flip sign
on the target. Here is a sufficient condition for obtaining both.

\begin{lemma}\label{twist}
Let $2k\le m$. Separate the first $k$ source columns as a group
and $C_k$ as another, with disjoint output intervals for all packets.
If an allocation to $\lambda'$ uses a bottom type of height strictly
larger than the height of its top type, then $\lambda$ has both signs
in the square of $S^L$.
\end{lemma}
\begin{proof}
Use an orthogonal sign intertwiner $J$ on $S^L$ and set
$F'=(J^{-1}\otimes J)F=(J\otimes1)^{-1}F(J\otimes1)$.
Lift the chosen local representations equivariantly before projection
by semisimplicity, within the spans of polytabloid pairs respecting
the allocation in both layers. Translate over allocations. Disjoint
projected sectors show that these lifts realize the full induction
$X$ inside the square.

For a nonzero pairing between one allocation and the $F'$-image
of another, each factor $\langle x,Jy\rangle$ on column polytabloids
requires that the two column systems meet transversally, by the
common transposition argument of Section~\ref{cyc}. The incidence
matrix is the Ferrers matrix of $L$. Indeed its first $i$ rows attain
the upper bound $\sum_j\min(i,L_j)$ by self-conjugacy, forcing equality
in every column. Thus the bottom labels of one allocation must belong
to the top group of the other. The pairing intertwines their permutation
subgroup, but restriction of the top type cannot attain the height
of the bottom type. It vanishes. Hence $X\perp F'X$,
and $(J\otimes1)X$ contains $\lambda$ and injects under each flip
projection.
\end{proof}

\subsection{A second quotient}
For the other construction we use the marked triangle of
\cite[Lemma 4.3 and proof of Proposition 4.1, \S4.5]{Universal}.
The quotient induces $W_{m-2}$ together with a complementary module
of size $K+2r$. The same alphabet is marked in both layers.
Transposition of source cells preserves the triangle and complement
and exchanges the two block systems on each, up to the ordering signs
of alternating vectors. Thus both cyclic factors are flip-stable,
and separation of the two position sets intertwines exchange with
the product flip.

Write $h_i=\lambda'_i$. Reserve $e_i\le h_i$ cells in column $i$
for the triangle and sort $h_i-e_i$ in decreasing order as $a_i$.
The complement fits whenever
\begin{equation}\label{band}
 \begin{gathered}
 1\le d\le4,\qquad 0\le j\le8,\qquad dj+7+d\le K,\\
 \sum_i\min(d,a_i)\ge K,\qquad
 \sum_{i\le j}\pos{\lfloor(a_i-d)/2\rfloor}\ge r .
 \end{gathered}
\end{equation}
Here $x_+=\max(x,0)$. To see why the cited construction applies to
reduced capacities, place $2r$ cells in even stacks on at most $j$
leading columns, leaving room for $d$ path cells in each. Complete
the path of size $K$ with at most $d$ cells per column. At least
$7+d$ path positions are outside the chosen columns, exactly the
clearance needed for the nonzero contraction in \cite[\S4.5]{Universal}.
Only the last containment step there uses the ambient diagram.
Return the loads to their original columns. The sorted residual has
size $N_{m-2}$ and contains the reserves. In particular reserves
three and two on distinct columns give a nonhook of height at least
three, so Proposition~\ref{cyclicprop} and columnwise induction give
both signs. We call \eqref{band} the band test.

\subsection{Allocation by cuts}
We record the flow tests used below. Pair consecutive intervening
lengths from the largest down, leaving the smallest single if needed.
A pair of area $A$ is represented by four colors of sizes as equal
as possible summing to $A$, a singleton by one color. Each color
can occur once per target column. When $\delta=1$ enforce the required
odd load of the first pair by preassigning one or three cells to a
column $p$ and barring its remaining colors there. Split only its
remaining area into colors. Denote the residual column capacities
by $z_i$, the number of colors by $D$ and the sum of the $t$ largest
demands by $A_t$.

For any $t$ colors, $a$ of them barred at $p$, their demand must be
at most
\begin{equation}\label{real}
 \sum_i\min(t,z_i)-\bigl[\min(t,z_p)-\min(t-a,z_p)\bigr],
\end{equation}
omitting the bracket without a bar. For each $(t,a)$ take the largest
demands in the two groups. If there are $B=\sum z_i-A_D\ge0$ cells
left for a staircase type, and $Q$ is the set of columns used by the
short type, require also
\begin{equation}\label{dummy}
 \sum_{i\in Q}\pos{z_i-t}\le A_D-A_t\qquad(0\le t\le D)
\end{equation}
when $p\notin Q$. These tests suffice. Give the unused cells to
a dummy color allowed unlimited load outside $Q$ and zero inside.
Minimizing at each column in an integral flow cut gives \eqref{real}
without the dummy and \eqref{dummy} with it, since outside $Q$ the
latter cut pays the full capacity. With $B=0$ only \eqref{real} is
needed. This is how we enforce the disjointness within $C_k$.

\section{Boundary shapes and the twisted test}\label{narrow}
The written proof in Sections~\ref{narrow}--\ref{finite} uses finite
searches. We give the tests here and identify the programs in the
computational supplement. Lean covers $n\ge65$ by its own case
reductions, without relying on these searches or their logs.

Write $w=\lambda_1$, $H=\lambda'_1$, $W_i=\sum_{a\le i}\lambda_a$
and $H_i=\sum_{a\le i}\lambda'_a$. Throughout, the three near-row
exceptions and sign can be set aside by the opening argument once
we have both signs elsewhere.

\subsection{Two rows and long hooks}
For a two-row target with second part at least three, take out
$\rho_4$ as a union of rows of $L$, one copy of each length. Use
the same two choices of output as in Section~\ref{hook}. In the
transposed leftover source, group equal column lengths and project
to their constant outputs. Each group supplies its trivial type,
and every group has area at most $7m/4+2\le n/2-5$. Thus the remaining
two-row target dominates the group sizes. Young's rule and addition
of sources finish this case.

Consider a hook with $H\ge3$ and $w\ge K-2$. If $w\le N-3$ choose
the least $1\le d\le4$ such that $w-K+d\ge2$ and $w-K+d\ne m-2$.
Use the band construction with $j=1$, placing $d+2r$ in column one
and $K-d$ cells in distinct singleton columns. Indeed $K\ge7+2d$,
and $H\ge2r+d+3$ by the width bound for $d=1$ and by $w\le3m-4$
for $d>1$. The residual hook has width $w-K+d$ and height at least
three, as required by Proposition~\ref{cyclicprop}.

If $w\ge N-2$, use $C_{m-2}$ and the first pair with trivial short
and pair types on $r$ and $T$ distinct singleton columns when $H=3$.
This leaves width $N_{m-2}-2$. When $H\ge4$ put one of the $T$ cells
in column one, leaving width $w_0=w-T-r+1\ge N-2m-2r\ge1$.
If $w_0=1$ or $m-2$, put two there instead, using $(T-1,1)$ for
the pair and increasing the residual width by one. In the first
case $m=10,r=17,w=53$, and in the second $H=N-3m+5$, so the residual
height is still at least three. In all cases the short type uses
disjoint columns from the staircase and an odd pair load is available.

\subsection{Widths two through five}
Apply Lemma~\ref{twist} to capacities $\lambda_i$. For $m\ge13$,
$m\ne14$, take $k=2$. For width two put staircase columns $(2,1)$
in the first two positions and take the first pair as one trivial type.
Its loads are all one when nonzero, so there is no parity restriction.
For widths three to five put a single column of height three first
and take the first two source columns individually trivial. In either
case the bottom height exceeds the top height. Put $(r)$ on $r$ other
columns and pair the intervening lengths. There is room, since
$n/5-2\ge r$. The residual area is $N+r-3$, with capacities at most
$w$, so the first $t\le w$ colors have capacity at least $t(N+r-3)/w$.
This pays their demands since
\[
 (N+r-3)/2\ge T,\qquad (N+r-3)/5\ge m+b+\delta
\]
by the bounds on $r$ (check $m=13,15$ separately). For $t>w$
all capacities saturate.

For $m\in\{10,11,12,14\}$ a small integer check uses the same
choices at widths two and three, also using the width-three rule
for width-four hooks. At width four otherwise and at width five,
take $k=3$, respectively staircase columns $(4,2)$ and $(5,1)$,
and respectively two and three colors for the first pair, together
with the single length $m-2$ in the top group. For odd $r$ reserve
one first-pair cell at any positive residual capacity in these last
two cases. The short columns now may be $u$ twos and $r-2u$ ones,
with $u$ even if $r$ is even. For reproducibility, enumerate
$\sum_{\ell=1}^w\ell c_\ell=n$, $c_w>0$, $c_\ell\ge0$, placing the
staircase and then the short columns in descending capacities.
Try all allowed $u$ and, where needed, each positive height for
the reserved cell. With $b_0$ barred colors, test \eqref{real} up to
$\min(D,w+b_0)$, since thereafter all columns
saturate. All $4\,189\,755$ histograms across the 61 parameter
pairs pass.\footnote{The second JavaScript block in
\nolinkurl{kronecker-hstz-small-boundaries.md} tests the histograms.}
These are ordinary bottom types, so the height comparison
is essential.

\subsection{A small sum of the first four rows}
Suppose $w\ge6$ and $W_4\le U=2m+3$, with hooks restricted to
$w\le K-3$. Again use $\lambda_i$ as capacities. Take $k=3$ and
put the staircase sign column of height six in position one. The
first pair and the single length $m-2$ give top height at most five.
Pair the lengths $4,\ldots,m-3$. With the first pair split into four
colors there are $D=2m-7-(m\bmod2)$ colors, each of size at least two.
Set $q=\lambda_4$ and $p=\lfloor U/4\rfloor$.

After taking out six the first capacity is at most $D$, except for
odd $m$ and $(2m-1,2,1,\ldots,1)$. Indeed a nonhook contributes at
least four in rows two to four, and $\lambda_2\le\lfloor U/2\rfloor
\le D$. In the exception use $k=4$ and reserve ten in the first
position. Take $(r)$ on singleton positions and, for odd $r$,
one further singleton for the first pair. The top four columns
supply two pairs of total height at most eight. Pair the intervening
lengths as usual. There are $2m-9$ colors, first residual capacity
$2m-11$, others at most two. The remaining singleton count is at least
$N+r-2m-2$, enough for any one demand. For $t\ge2$ the excess over
$t$ is at most $D_{\rm new}-t$ for $t\le D_{\rm new}=2m-9$, paid by
the omitted colors.

In the regular case designate one tail position $i\ge5$ for an odd
first-pair load of one if $\delta=1$. Place the short type on the
other tail positions with heights at most four, in equal consecutive
pairs for even $r$. For descending clipped capacities $c_i$, pairing
gives at least $\sum c_i-4$ cells since
$\sum(c_{2i-1}-c_{2i})\le4$, padding by zero. The available amount
is at least $4(n-U-2p)/p-4\ge r$ by substitution for $m\ge22$
and the finite checks below.

For $1\le t\le q$ the unrestricted capacity in \eqref{real} is at least
\begin{equation}\label{low}
 t(N+r-U-\delta)/q+3t+\min(t,\pos{q-7}).
\end{equation}
The tail still has area at least $N+r-U-\delta$ with heights at most
$q$, and only the first leading position lost cells. For $m\ge22$
each demand is at most $m-2$, and \eqref{low} is at least $(m-1)t$.
For $q\le7$ the tail alone suffices. Otherwise replace the denominator
by $p$ and include $3t$. The coefficient of $t$ is at least
$m+(2r-8)/m$ for even $m$ and $m-1+(2r-4)/(m+1)$ for odd $m$.
The last term in \eqref{low} covers any odd-case deficit, at most
one. The barred colors cost at most $t$. For $10\le m\le21$ iterate
over the admissible $r$, $1\le q\le p$, $1\le t\le q$, and
$0\le a\le\min(4,t)$ with $t-a\le D-4$. In each case the ceiling
of \eqref{low} covers the largest $a$ first-pair demands plus the
largest $t-a$ other demands plus $\delta a$. The same loop verifies
the paired capacity bound.\footnote{Use the first JavaScript block in
\nolinkurl{kronecker-hstz-small-boundaries.md} and the narrow cases in
\nolinkurl{kronecker-refined-hstz-intermediate-16.md}.}

For $q<t\le D$, only the first three capacities can exceed $t$.
If at most one does, the excess is at most $D-t$. Otherwise it is
at most $U-6-q-2t$. The omitted colors pay at least $2(D-t)$.
This leaves room for the forbidden loss of at most four, since in
the first case a loss requires $t\le q+3$ and $D-p-3\ge4$, and in
the second $2D-U+6+q\ge4$. Thus Lemma~\ref{twist} applies.

\section{A large sum of the first four rows}\label{direct}
There remain nonhooks of height at least three, width at least six,
with $W_4\ge K+5$. Here we use $\lambda$ itself. Choose
$1\le d\le4$ with $W_d\ge K+5$, and put
\[
 j=\min(8,\lfloor(K-7-d)/d\rfloor),\qquad S=2r+3+j(d+1).
\]
Reserve three and two cells in the first two columns. The path
capacity in \eqref{band} suffices. If the band test fails then
$H_j\le S$, since $a_i\le2\pos{\lfloor(a_i-d)/2\rfloor}+d+1$
and at most five cells were removed. Hence $1\le q=h_j\le S/j$
as $n>S$.

\subsection{Using the remaining columns}
Choose $8\le k\le m-2$ satisfying
\begin{equation}\label{choose}
 N_k-2k\ge\max\{q+4,S-2m+5-(j-2)q\}.
\end{equation}
Use $C_k$, the first pair and the paired intervening lengths.
There are $D=2m-2k-((m-k-2)\bmod2)$ colors. For odd $r$
use one tail column beyond $j$ for a first-pair cell and give its
remaining cells to the staircase. Exclude that column from the flow.

For the short type, descending tail columns as above allow at least
\[
 C=4(n-S-\delta q)/\max(4,q)-4
\]
cells. If $C\ge r$ put $a=0$. Otherwise try $a=\min(r,8)$,
requiring $j,q\ge4$ and $C\ge r-a$. Put $f=\lfloor a/2\rfloor$
and $c=\lceil a/2\rceil$ in columns $j-1,j$ respectively when $a>0$.
Take $r-a$ cells greedily in the tail, up to four per column,
in equal consecutive pairs for even $r$. The staircase will use
the initial reserves and all cells left by the flow. Its free area
is $B\ge N_k-4-q$.

For $q<t\le D$ only leading columns can exceed $t$. If $u>0$ do,
the excess is at most $S-(j-u)q-ut\le S-(j-1)q-t\le B+D-t$
by \eqref{choose}. This proves \eqref{real}. For $1\le t\le\min(q,D)$
set $v=N+r-S+a-\delta q$ and $e=\one_{a>0}$. It suffices to check
\begin{equation}\label{small}
\begin{aligned}
 A_t\le{}&
 \lfloor v/q\rfloor t+\min(t,v\bmod q)+(j-2-2e)t\\
 &+\min(t,\pos{q-3})+\min(t,\pos{q-2})\\
 &+e\bigl(\min(t,q-f)+\min(t,q-c)\bigr).
\end{aligned}
\end{equation}
Indeed concentrating the residual tail area, at least $v$, into full
$q$-columns and one remainder minimizes the truncated total. The
remaining terms count only the guaranteed leading capacities.

For \eqref{dummy} the contribution of the mandatory short columns
in the tail vanishes at $t\ge q-1$. Otherwise it is at most
\begin{equation}\label{short}
 \lfloor(r-a)/4\rfloor\pos{q-4-t}
 +(2-\delta)\pos{q-1-t}+6(1-\delta)\one_{t<4}.
\end{equation}
The first term covers all full loads of four. For odd $r$ at most
one other column retains cells. For even $r$, at most two columns
of height at least four can be partially filled, at a final pair
or a crossing to lower heights. For pairs of heights at most three,
the residual differences of fully used pairs telescope to at most
three. If the last low pair is partial with smaller height $u$,
the earlier differences sum to at most $3-u$, and this pair leaves
at most $3+u-2$. These bounds allow the six in \eqref{short}.
When $a>0$ add
\begin{equation}\label{leading}
 \pos{S-(j-1)q-f-t}+\pos{q-c-t}
\end{equation}
for the two leading short columns. Compare the total with $A_D-A_t$
for $0\le t\le D$. Passing these tests produces a staircase constituent
with both signs by the three and two reserved cells. The disjoint short
allocation and the quotient of Section~\ref{packets} give both signs
on $\lambda$.

\subsection{Why this suffices at large indices}
For $m>100$ take $d=4,j=8,S=2r+43$ and $k=\lfloor m/4\rfloor$.
Put $p=\lfloor S/8\rfloor\le(3m+47)/8$. The left side of
\eqref{choose} is at least $m^2/32-5m/8+2$, enough even for
$\max(p+4,S-2m+p+5)$. We have $C\ge r$ by substitution,
so $a=0$. Each demand is at most $m-2$. Since
$N-r-43\ge(m-1)p$, the tail alone supplies $(m-2)t$ for $t\le q$.
For $t<q-1$ the omitted demand is at least
$N-N_k-1-(m-2)t$, while \eqref{short} is at most
\[
 (3m/8+5/2)((3m+39)/8-t)+6 .
\]
The lower bound exceeds this affine upper bound at both $0$ and
$(3m+39)/8$, using $N_k\le m^2/32+m/8$. This proves all cuts.

For $m\le100$ take the least eligible $d$. When $d>1$ we can discard
the parameters if
\begin{equation}\label{exclude}
 n>\max\{S+K+3,\lfloor S(K+4)/(j(d-1))\rfloor\}.
\end{equation}
Indeed $W_{d-1}\le K+4$. If the two strips of $j$ columns and
$d-1$ rows miss their corner they cover the diagram and overlap
in at least one cell. Otherwise the uncovered rectangle has sides
bounded by $S/j-d+1$ and $(K+4)/(d-1)-j$. Subtracting the overlap
gives the second bound \cite[Lemma 6.1]{Universal}.

The following is a finite arithmetic check. For $13\le m\le100$,
$m\ne14$, iterate over all admissible positive $r$, $1\le d\le4$,
$1\le q\le\lfloor S/j\rfloor$. Of the $290\,931$ tuples, each is
excluded by \eqref{exclude} or passes with the least $k\ge8$ satisfying
\eqref{choose}. The tests are $k\le m-2$, the conditions for $a$,
\eqref{small}, and \eqref{dummy} using \eqref{short} and
\eqref{leading}. They involve only integer comparisons after clearing
denominators.\footnote{Use the function \texttt{generic} in
\nolinkurl{kronecker-refined-hstz-indices-11-14.js} with the loop bounds
given here.} This leaves $m=10,11,12,14$.

\section{Four residual indices}\label{finite}

Here we describe the remaining finite verification. All decisions use
integer counts, and each successful test supplies the two signs for
the original target. In particular we enumerate both orientations.

\subsection{Indices 11, 12 and 14}
Enumerate the diagonal hooks. After $l$ hooks, if the southeast
remainder has area $R>0$, try every positive pair $x,y$ with
$xy\ge R$, $x+y-1\le R$ such that the next row $l+x$ and column
$l+y$ fit the previous lengths. Recurse on $R+1-x-y$. At zero,
complete the profiles by counting rows or columns of the opposite
prefix reaching each remaining position. This visits every shape,
as removing one diagonal hook is precisely removing the outer row
and column of the remaining diagram.

Stop a branch if any of the following tests succeeds.
\begin{enumerate}
\item Upper-bound every unknown row by the smaller of $l+R$ and
the last known row. If this gives $W_4\le K+4$, Section~\ref{narrow}
applies.
\item Try \eqref{band} for each $d=1,\ldots,4$ with the largest
permitted $j$. Once the first two column heights are known, the
losses from reserving three and two are exact. Known row sums and
known reduced column heights give lower bounds for the two tests.
\item Once the first row prefix reaching $K+5$ determines $d$,
Section~\ref{direct} applies if its checks pass for every possible
$q$, or for the known $h_j$. A value $h_j>S/j$ forces the band
alternative.
\end{enumerate}
The last two tests require room for both reserves. At a complete shape
apply the tests again and discard cases of Section~\ref{narrow}.
These steps use only monotone bounds on completions. Together the
search for 11 and 14 visits $234\,379\,979$ nodes, and that for 12
visits $323\,607\,600$.\footnote{The prefix searches are in
\nolinkurl{kronecker-refined-hstz-indices-11-14.js} and
\nolinkurl{kronecker-refined-hstz-index-12.js}.} The nonempty residual lists have sizes
\[
\begin{array}{c|c|r}
 m&r&\text{numbers of targets, in order}\\ \hline
 12&13\text{--}16&276,\ 647,\ 1283,\ 2249\\
 12&17\text{--}20&9770,\ 19722,\ 36088,\ 59825\\
 14&21\text{--}23&680,\ 1608,\ 3216 .
\end{array}
\]

On each residual target try the following finite choices, accepting
as soon as the exact cuts \eqref{real} and \eqref{dummy} pass.
\begin{itemize}
\item Use $C_8$ with a three and two reserve on any two columns and
the remaining staircase area free. At $m=12$ also try $C_4$ with
fixed staircase columns $(9,1)$. Indeed $(2,1^8)$ has both signs in
$W_4$ by \eqref{hookprod} with $j=2$.
\item Alternatively use $\lambda_i$ as capacities and Lemma~\ref{twist}
with $C_3$, fixing the staircase column of height six in any position.
The top is the first pair and the single length $m-2$.
\end{itemize}
Place the short type greedily away from the reserves, using the
descending or ascending order of capacities, also trying cyclic shifts
of the order by up to four positions. Fill to four or the available
height, in equal pairs for even $r$. For odd $r$ try one or three
first-pair cells in any residual column outside the short type.
Pair intervening lengths adjacently, trying every possible location
of a lone length if their number is odd. All residuals pass. For
example at $m=14,r=23$ the direct choice accounts for 3058 targets
and the twisted one for 158.

\subsection{Index 10}
Here $5\le r\le17$. The smaller available staircase makes it useful
to store a list of individual doubly occurring cyclic types.
For $W_3$ take
\[
 (4,1,1),\ (3,3),\ (3,2,1),\ (3,1^3),\ (2,2,1,1),\ (2,1^4).
\]
For the unnormalized polytabloid generator $u$, the sums
$\sum_{g\in S_6}\chi^\lambda(g)\langle u,g(1\pm F)u\rangle$
in this order are
\[
 (540,1680),\ (270,540),\ (2142,1230),\
 (900,2760),\ (1530,2520),\ (2070,2700).
\]
Expand both polytabloids over the column permutations with their signs
and use orthonormal tabloids. The central idempotent formula makes
positivity sufficient. For $4\le k\le7$ take all types certified by
\eqref{hookprod} with $j=2$ (test the sorted-column constituent
after removing $(2,1)$ from the transpose against the remaining
content), or propagated from the lists by the one- and two-row cuts
of Proposition~\ref{cyclicprop}. For $k=8$ use that proposition.

Enumerate nonincreasing target columns for each $r$ and each least
$d\le4$ reaching $W_d\ge K+5$. Here is the full test for pruning
prefixes.
\begin{enumerate}
\item Stop on a successful band test with the usual reserves.
On failure $H_i\le2r+3+(d+1)i$ for $i\le j$, by the same estimate
as for $H_j$. Reject prefixes violating these bounds or the chosen
$d$.
\item With remaining area $R$ and last height $L_0$ (initially $n$),
let $u_d,u_4$ be the amounts still needed to reach $K+5$ in
$W_d,W_4$, respectively, clipped at zero. Reject if either exceeds
$R$. The largest $t$ columns of any tail have total at most
\[
 f(t)=\min(R,tL_0,dt+R-u_d,4t+R-u_4),
\]
since the total excesses above $d$ and four are at most $R-u_d$
and $R-u_4$. The positive increments of this concave function
give a tail majorizing every possible completion. If even this tail
makes $W_{d-1}\ge K+5$, reject by concavity of clipping.
\item For $3\le k\le8$ try the listed staircase types and all allowed
short types of Section~\ref{packets}. Place their combined sorted
column list on the known columns in order, requiring containment.
For odd $r$ preassign one or three first-pair cells on one known
residual column, barring it for further cells of that pair.
Use the majorizing tail for the remaining flow.
\end{enumerate}
For clarity, here one may send each pair's whole area to target
columns at capacity four per column, a singleton at capacity one.
For any subset $I$ of columns the residual sum must be at most
$\sum_b\min(A_b,c_b|I\cap J_b|)$, where packet $b$ has remaining
area $A_b$, bound $c_b$ and allowed set $J_b$. This is sufficient
by integral flow since the totals agree. Test the largest sums at
each cardinality, separately including and excluding the barred
column if present. All fixed charges are on known columns, so replacing
the majorizing tail by any completion only weakens these requirements.
A success therefore settles the entire prefix.

If unsettled, try every permissible next column. At a complete shape
also allow the band test with arbitrary reserves, requiring that either
$N_8>2w$ or a reserve has height three or more, and that either two
reserves have height at least two or $h_1<N_8-8+1$. The first
condition forces height at least three. The second excludes both
bad shapes in Proposition~\ref{cyclicprop}. Finally try the twisted
test with $3\le k\le5$. Use the sign column of size $N_k$ or columns
$(N_k-1,1)$ on the first positions of the transpose capacities,
then short columns as above. Pair adjacent lengths separately inside
the top $k$ and in the middle, counting four rows per pair and one
per singleton. Require bottom height greater than the top bound
and check \eqref{real} with no slack, trying each position for the
odd token when needed. The 52 searches visit $5\,537\,081$ nodes
and test $245\,808$ complete profiles, with none left unresolved.\footnote{See
\nolinkurl{kronecker-hstz-index10.js}.}
This finishes the construction for $n\ge65$.

\section{Character certificates}\label{character}
Let $\pi^{[2]}$ be the cycle type obtained from $\pi$ by replacing each
even cycle by two cycles of half its length. Write
$z_\pi=\prod_i i^{m_i}m_i!$ for the centralizer order, with $m_i$
the number of parts $i$. Since
$\operatorname{tr}((A\otimes A)F)=\operatorname{tr}(A^2)$,
the two multiplicities for $D,\lambda\vdash n$ are
\begin{equation}\label{class}
 \frac12\sum_{\pi\vdash n}\frac{\chi^\lambda(\pi)}{z_\pi}
 \bigl(\chi^D(\pi)^2\pm\chi^D(\pi^{[2]})\bigr).
\end{equation}
For small staircases evaluate with integer weights $n!/z_\pi$,
then divide by $2n!$. To evaluate a character remove each cycle of
length $j$ in turn. Lower any one beta number $\theta_i+\ell-i$ by
$j$, discarding negative or repeated values, and sum recursively
with the sign of the permutation sorting the result. Here $\ell$
is a padded length for the partition $\theta$. This is the
Murnaghan--Nakayama rule, with initial value one at the empty diagram.

\begin{table}[htbp]
\caption{Self-conjugate witnesses by diagonal hook lengths.
A hook of length $2a+1$ has arm and leg both $a$.}\label{witness}
\centering\small
\begin{tabular}{rl@{\qquad}rl@{\qquad}rl}
$n$&Hooks&$n$&Hooks&$n$&Hooks\\ \hline
10&7,3 & 29&15,9,5 & 48&21,15,9,3\\
11&7,3,1 & 30&15,9,5,1 & 49&21,13,9,5,1\\
12&9,3 & 31&17,9,5 & 50&21,15,9,5\\
13&9,3,1 & 32&17,9,5,1 & 51&21,15,9,5,1\\
14&9,5 & 33&17,11,5 & 52&23,15,9,5\\
15&9,5,1 & 34&17,11,5,1 & 53&23,15,9,5,1\\
16&11,5 & 35&19,11,5 & 54&23,15,11,5\\
17&11,5,1 & 36&17,11,7,1 & 55&23,15,11,5,1\\
18&13,5 & 37&19,11,7 & 56&23,17,11,5\\
19&11,7,1 & 38&17,11,7,3 & 57&23,17,11,5,1\\
20&13,7 & 39&17,11,7,3,1 & 58&25,17,11,5\\
21&13,7,1 & 40&19,11,7,3 & 59&23,17,11,7,1\\
22&11,7,3,1 & 41&19,11,7,3,1 & 60&23,15,11,7,3,1\\
23&13,7,3 & 42&19,13,7,3 & 61&23,17,11,7,3\\
24&13,7,3,1 & 43&19,13,7,3,1 & 62&23,17,11,7,3,1\\
25&15,7,3 & 44&21,13,7,3 & 63&25,17,11,7,3\\
26&13,9,3,1 & 45&19,13,9,3,1 & 64&25,17,11,7,3,1\\
27&15,9,3 & 46&21,13,9,3 &  & \\
28&13,9,5,1 & 47&19,13,9,5,1 &  & \\
\end{tabular}
\end{table}

\begin{proof}[Completion of Theorem~\ref{all}]
Use Table~\ref{witness} for $10\le n\le64$.
In each degree the witness maximizes the Specht dimension among
self-conjugate shapes. The search orders candidates by increasing
hook product, using the hook-length formula. To evaluate
\eqref{class} for all targets at once we use the recursion for the
ordinary square from~\cite[\S7 and Appendix B]{Universal} and
add a second vector for the flip trace. Let $R_j$ denote the signed border-strip addition
matrix of length $j$. Start with two copies $v,w$ of the unit vector
of $D$. At remaining size $s$, enumerate cycle lengths in weakly
decreasing order. For a next part $j\ge2$ already used $e$ times,
pass down
\[
 R_j^\top v,\qquad
 \begin{cases}
 R_j^\top w& j\text{ odd},\\
 (R_{j/2}^\top)^2w& j\text{ even}.
 \end{cases}
\]
Raise both returned vectors by $R_j$ and divide by $j(e+1)$.
Also include the all-ones branch
$d_s(d_s^\top v)^2/s!$ and $d_s(d_s^\top w)/s!$, with $d_s$ the
dimension vector and $d_0=1$. Sum the branches. This computes the
ordinary and flip terms since the target character always uses the
original cycles. The factor $j(e+1)$ accumulates exactly $z_\pi$.

Work modulo $67\,108\,859$ and, as needed, $67\,108\,837$, primes
larger than every degree here. A nonzero sum or difference certifies
positivity because the multiplicity is a nonnegative integer.
A zero residue alone gives no absence conclusion. The archived run covers $12\,308\,042$
targets and reports nonzero residues for all $24\,615\,644$ signed
tests outside the four exceptions. The program also tests the four
exceptional labels once each per degree, bringing the number of
tests to $24\,615\,864$. The second prime resolves a test at $(23,18,9,6,5,2,1)$
in degree 64 without changing the source. Nie~\cite[Lemma 11.1]{NieAll}
reports successful character tests for the same sources through degree
63 and for a different source in degree 64. The introductory argument
handles the four exceptions and proves the theorem.
\end{proof}

\section*{Declarations}
\declaration{Formal verification and availability}
Lean proves Theorem~\ref{all} for $n\ge65$, its universality
clause for every $n\ge10$, and Theorem~\ref{stair} for $m\le3$
and $m\ge8$ without external computational hypotheses. The JavaScript
checks in Sections~\ref{induction}--\ref{hook} and
\ref{narrow}--\ref{finite} belong to the written
proof alone.

The two remaining cases use the namespace \texttt{KiwiLean.S0047}.
The claim for degrees 10 through 64 in \texttt{Hybrid.all\_degrees}
assumes nonzero residues of $2n!$ times \eqref{class} for the 55
witnesses of Table~\ref{witness}. For $\rho_4,\ldots,\rho_7$
the declaration \texttt{Hybrid.all\_staircases} has the analogous
hypothesis. In particular $\rho_6$ requires a separate test because
the table uses another partition of 21. The universality implication
\texttt{universal\_of\_optimal\_exterior} has no such premise.

On 3 January 2027 the 55 character calculations were repeated
with the supplied JavaScript verifier. All agreed with the
\href{\repo/66140f57e89e88b9c1500debf371e1b1ccf5358a/results/algebra-and-coding/s0047-bessenrodt-bowman-split-kronecker-squares/replay/finite-fixed.log}{archived results},
covering $12\,308\,042$ partitions and $24\,615\,644$ required
residues. The four staircase checks were also repeated. This
arithmetic check is separate from the Lean build.

The \href{\repo/66140f57e89e88b9c1500debf371e1b1ccf5358a/formalization/S0047-SCOPE.md}{formalization notes}
describe the replay of 994 local modules with the pinned Saxl and
TauCeti dependencies. The package also contains a Lean exporter, for 995 Lean files in all. In the formalization directory run
\begin{center}
\texttt{bash replays/check-s0047-hybrid.sh}
\end{center}
The default replay checks
the Lean proofs, prints their axiom dependencies and recomputes the
external arithmetic with Python and Node.js. The Python driver
\nolinkurl{optional/s0047-finite-work/hybrid-replay.py}
also accepts the option \texttt{-{}-check-archive}. With this option
it checks the 55 archived records
and reruns the four staircase tests. The JavaScript character recursion,
partition enumeration, modular operations and runtime remain outside
the kernel. The \href{\repo/66140f57e89e88b9c1500debf371e1b1ccf5358a/results/algebra-and-coding/s0047-bessenrodt-bowman-split-kronecker-squares/REPLAY.md}{computational supplement}
describes the programs for the written proof.

\kiwideclarations{Archive}{the reductions to finite character sums and the universality implication}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}